\documentclass{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,microtype}
\UseMicrotypeSet[expansion]{basictext}
\usepackage{graphicx,booktabs,tikz,capt-of}
\usetikzlibrary{arrows.meta,calc,decorations.markings}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={An explicit description of the Alpöge–Claude homotopy 4-sphere},
 pdfauthor={R. İnanç Baykur}}

\allowdisplaybreaks[4]
\newtheorem{mainthm}{Theorem}

\newtheorem{corollary}[mainthm]{Corollary}
\newtheorem{lemma}{Lemma}
\newtheorem*{proposition}{Proposition}
\theoremstyle{definition}
\newtheorem*{remark}{Remark}
\definecolor{ink}{HTML}{1C354C}
\definecolor{slate}{HTML}{43596E}
\definecolor{blueA}{HTML}{1F62AE}
\definecolor{redB}{HTML}{C43451}
\definecolor{violetR}{HTML}{78578E}
\definecolor{greenC}{HTML}{007A4A}
\definecolor{amber}{HTML}{AC5300}
\newcommand{\Ac}{Alp\"oge--Claude}
\newcommand{\src}[1]{{\small\ttfamily #1}}
\newcommand{\Z}{\mathbb Z}

\newcommand{\sub}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\ac}[1]{\cite[#1]{AC}}

\newcommand{\rr}{\textcolor{violetR}{R}}
\newcommand{\gr}[1]{\textcolor{greenC}{#1}}
\newcommand{\am}[1]{\textcolor{amber}{#1}}

\newcommand{\Y}[1]{\#^{#1}(S^1\times S^2)}
\begin{document}
\title[The Alp\"oge--Claude homotopy 4-sphere]
{An explicit description of the Alp\"oge--Claude homotopy 4-sphere}
\author[R. \.{I}. Baykur]{R. \.{I}nan\c{c} Baykur}
\address{Department of Mathematics and Statistics, University of Massachusetts,
Amherst, MA 01003, USA}
\email{inanc.baykur@umass.edu}
\date{}

\begin{abstract}
The goal of this expository note is to provide an explicit picture of
one of the recent homotopy \(4\)-spheres~\cite{AC} for anyone interested
in investigating it further. We draw balanced genus-\(9\) trisection diagrams
for the \Ac\ sphere \(X_1\) and the quotient \(Q\) of a
homotopy \(S^2\times S^2\) by an involution. The torus surgery from
\(Q\) to \(X_1\) changes just two curves. Destabilizing
the trisection of \(Q\) gives another proof that \(Q\) is diffeomorphic
to \(S^4\). From the trisection of \(X_1\) we obtain a Kirby diagram
with three \(1\)-handles, six \(2\)-handles and three \(3\)-handles.
Using the six attaching words, we give a computer-assisted proof that
\(X_1\) is a homotopy \(4\)-sphere.
\end{abstract}
\AddToHookNext{cmd/@settitle/before}{\topskip=14pt\relax}
\maketitle
\vspace{-2.65\baselineskip}

\setlength{\parskip}{1.65pt}
\enlargethispage{.85\baselineskip}
\section{Introduction}

Let \(Y\) be the \(4\)-manifold of~\ac{\S2}, with involution
\(\iota\) fixing a torus.
By~\cite[Proposition~4.2]{K}, \(Y\) is homeomorphic to \(S^2\times S^2\).
Write \(Q=Y/\iota\) for the smooth quotient and \(F\subset Q\) for the
image of the fixed torus. A multiplicity-one logarithmic transform along
\(F\) gives our homotopy \(4\)-sphere \(X_1\), in Kronheimer's
notation~\cite[(10.3)]{K}.

\begin{mainthm}\label{main}
\(X_1\) and \(Q\) admit the balanced \((9;3,3,3)\)
trisections given in Figures~\ref{fig:X} and~\ref{fig:Q}, respectively.
\end{mainthm}

The diagrams share \(25\) of their \(27\) curves. The surgery replaces the
other two by geometric duals.

\begin{corollary}\label{standard}
The quotient \(Q=Y/\iota\) is diffeomorphic to the standard \(S^4\). In fact, the
trisection in Figure~\ref{fig:Q} destabilizes to genus \(0\).
\end{corollary}

This gives an independent proof of~\ac{Theorem~G.1, p.~249} for all
choices in the construction.

\begin{corollary}\label{cor:kirby}
The Kirby diagram in Figure~\ref{fig:kirby} gives a handle decomposition
of \(X_1\).
\end{corollary}

In Section~\ref{sec:pi} we check directly that the six attaching words
in Figure~\ref{fig:kirby} normally generate the free group on the three
\(1\)-handles. This gives an independent, computer-assisted verification
that \(X_1\) is a homotopy \(4\)-sphere.

I wanted to get an explicit description of \(X_1\) along with the knotted
\(2\)-torus \(F\) in \(S^4\) that gives rise to it by surgery.
Given the complexity of the gluing data in~\cite{AC,K}, it appeared that
a direct approach would require far more computation than anyone could
reasonably do by hand, so I turned to AI assistance (ChatGPT Astra).
I first tried to realize \(F\) as a component of a regular fiber of
a broken Lefschetz fibration over \(S^2\). Of the approaches I tried, trisections in the sense of Gay and Kirby~\cite{GK}
proved best suited to working with AI.
The first triangulations led to genera as high as
\(336\). Even the two genus-\(21\) diagrams in the proof have
\(34{,}016\) crossings when superimposed. It took Astra many rounds of
simplification to get down to genus \(9\).
I also wanted to see directly why the quotient was standard. Here the
destabilizations worked like magic. After the first four, the intersection
graph in Figure~\ref{fig:five} is a tree. Removing leaves gives the last
five destabilizations. Lemma~\ref{forest} gives a general criterion for a
trisection of a closed \(4\)-manifold with \(b_1=0\) to destabilize to
genus \(0\). It may be of independent interest to trisectors (though I
imagine it is known to experts).

I hope that by making these pictures available to everyone, in particular
to those who may not have access to the AI models used here, we can get a
better understanding of \(X_1\). Can one, for instance, cancel any of
the three \(1\)-handles or any of the three \(3\)-handles in
Figure~\ref{fig:kirby}
(cf.~\cite[Problem~4.118]{K3})? I have not managed to do so. Suppose \(X_1\)
is indeed exotic, as claimed in~\cite{AC}. Canceling all three \(1\)-handles against three
\(2\)-handles would then give a three-component counterexample to
Generalized Property~R~\cite[Problem~1.10]{K3}. A smooth embedding in \(S^4\) of
the handlebody in Figure~\ref{fig:kirby} up through the \(2\)-handles
would give a counterexample to the smooth Schoenflies conjecture~\mbox{\cite[Problem~4.23]{K3}}.

In Section~\ref{sec:proof} we identify the two manifolds by tracing the
surgery on \(F\) through a common genus-\(21\) splitting.
For Corollary~\ref{standard} we use the gluing and face chart estimates
of~\ac{\S2 and Appendix~B.1--B.2} in the coordinates of~\cite[\S5 and Appendix~A]{K}.
We use neither the fundamental group calculation of~\ac{\S3} nor the
open book of~\ac{Appendix~G}.

The supplement (Appendices~A and~B and verification tables) and calculation files are available on request.

\subsection*{Conventions}
Each pair of cut systems in a \((g;k_1,k_2,k_3)\) diagram gives a
Heegaard diagram for \(\Y{k_i}\). When \(\chi=2\), we have
\(g=k_1+k_2+k_3\), so in the balanced case we usually specify only the genus.

\subsection*{Acknowledgements}
Thanks to Zolt\'an Szab\'o, Peter Kronheimer and Tom Mrowka for helpful exchanges.

All the figures, calculations and the draft that follow below are prepared by ChatGPT.

\clearpage
\setlength{\parskip}{.04in}
\section{The two trisections}\label{sec:diagrams}
\subsection{Reading the diagrams}\label{sec:pairs}
We draw both diagrams on the same genus-\(9\) surface \(\Sigma_9\).
They have the first two cut systems \(A,B\) and seven curves
\(\rr=\{\rho_1,\ldots,\rho_7\}\) of the third in common. We write
\[
 C=\rr\cup\{\gr{\gamma_8},\gr{\gamma_9}\}\quad\text{for }X_1,
 \qquad D=\rr\cup\{\am{\delta_8},\am{\delta_9}\}\quad\text{for }Q.
\]
\begin{center}
\makebox[\linewidth][c]{\includegraphics[width=1.068\linewidth,trim=7 10 7 10,clip]{sphere.pdf}}
\captionof{figure}{The trisection of \(X_1\). \textcolor{blueA}{Blue}
and \textcolor{redB}{red} give \(A,B\), and \textcolor{violetR}{violet}
and \gr{green} give \(C\). One arrow marks \(\gamma_8\) (slot \(11\)
on \(\pm9\)), two mark \(\gamma_9\) (slot \(6\) on \(\pm8\)).}\label{fig:X}
\end{center}
In both pictures we recover \(\Sigma_9\) by identifying the two circles
in each row by reflection in the vertical midline. Count from the long
tick, counterclockwise on \(+j\) and clockwise on \(-j\). So, for instance,
if we follow \(\gr{\gamma_8}\) to slot \(11\) on \(+9\), we pick it up again
at slot \(11\) on \(-9\).

\enlargethispage{1.25\baselineskip}
Each system cuts \(\Sigma_9\) into a sphere with \(18\) holes. To check
the five Heegaard diagrams \(BA,BC,BD,AC,AD\), read the second system as
relators in the basis dual to the disks of the first. A generator
occurring just once, with either sign, in a cyclically reduced relator
can be eliminated. For instance, with suitable orientations
\(\gr{\gamma_8}\) and \(\am{\delta_9}\) both read \(xy\) up to cyclic
permutation, where \(x,y\) are dual to two distinct red disks.
Thus for \(BC\) and \(BD\) we can start by substituting \(y^{-1}\)
for \(x\). In all five cases six eliminations leave three generators
and three trivial relators.
Thus each pair gives \(\Y{3}\)~\cite[p.~1543]{AGK}, as required
by~\cite[Definition~3]{GK}.

\begin{remark}
\setlength{\abovedisplayskip}{3pt}
\setlength{\belowdisplayskip}{3pt}
Keeping \(A,B\) fixed, we can take the surface-framed links
\[
 L_Q=\{\rho_3,\ldots,\rho_7,\am{\delta_8}\},\qquad
 L_{X_1}=\{\rho_3,\ldots,\rho_7,\gr{\gamma_9}\},
\]
which differ in just one component (verification tables, p.~5).
\end{remark}
\clearpage
\subsection{The torus surgery}\label{sec:local}
Write \(W=Q\setminus\operatorname{int}\nu F\) and let \(W(s)\) denote the
filling with meridian \(s\). Let \(m\) be the meridian of \(F\) and \(b\)
the parallel of the base oval at constant fiber coordinate.
Since \([b]=4[m]\) in \(H_1(W)\) by~\ac{Proposition~3.8}, the parallel
\(\lambda=b-4m\) is null-homologous in \(W\). Thus
\vspace{8.890pt}
\[
            Q=W(m),\qquad X_1=W(m+\lambda)=W(b-3m).
\]
\begin{center}
\makebox[\linewidth][c]{\includegraphics[width=1.068\linewidth,trim=7 10 7 10,clip]{quotient.pdf}}
\captionof{figure}{The trisection of \(Q\). In \am{amber}, \(\delta_8\) encloses
\(-5\) and \(+9\), and \(\delta_9\) encloses \(-8\).}\label{fig:Q}
\end{center}
\enlargethispage{\baselineskip}
Each \(\gr{\gamma_i}\) meets \(\am{\delta_i}\) once in its own
punctured torus. The intersection pairing between the Lagrangians
spanned by \(C\) and \(D\) has rank two. Their intersection thus has
rank seven, so on this marked surface we cannot arrange for the two
systems to share any more curves.

The reason we change two curves is already visible in genus \(21\).
In Section~\ref{sec:sectors} we do surgery on \(s\subset P\times\{0\}\)
in a thickened punctured torus \(P\times[-1,1]\) with the page framing.
Both copies \(s_\pm=s\times\{\pm1\}\) then bound disks.
\par\smallskip
\begingroup
\centering
\begin{tikzpicture}[x=1.55cm,y=1.55cm,>=Stealth, line cap=round]
\foreach \q/\flip/\lab in {0/1/+,1.95/-1/-}{
\begin{scope}[shift={(\q,0)}]
\node[ink, font=\small,inner sep=0pt] at (.5,1.18){$P_{\lab}$};
\begin{scope}[shift={({(1-\flip)*.5},0)},xscale=\flip]
\fill[ink!3](0,0)rectangle(1,1);
\draw[slate,thin](0,0)rectangle(1,1);
\draw[draw=slate,fill=white,thin](.228,.604)circle[radius=.068];
\draw[amber,line width=1.15pt](0,.446)--(1,.446);
\draw[amber,->,line width=1.15pt](.42,.446)--(.64,.446);
\draw[greenC,line width=1.1pt](.55,0)--(0,.183333)
(1,.183333)--(0,.516667) (1,.516667)--(0,.85) (1,.85)--(.55,1);
\draw[greenC,line width=1.1pt,->](.62,.64333)--(.395,.71833);
\draw[slate,->,thin](0,-.096)--(1,-.096)node[pos=.5,below=2pt,inner sep=0pt,font=\scriptsize]{$m$};
\draw[slate,->,thin](-.109,0)--(-.109,1);
\end{scope}
\node[slate,font=\scriptsize]at ({.5-.73*\flip},.5){$b$};
\end{scope}}
\end{tikzpicture}
\par
\captionof{figure}{The two faces of \(P\times[-1,1]\), with opposite sides of each
square identified. The slopes \am{\(m\)} and \gr{\(b-3m\)} meet once on each
face, with opposite signs.}\label{fig:slope}
\endgroup
\clearpage
\enlargethispage{.85\baselineskip}
Indeed, cutting \(P\) along an essential arc missing \(s\) gives
an annulus, whose thickening is a solid torus with core \(s\).
The page framing gives disjoint annuli from \(s_+,s_-\) to meridians of
the new solid torus. Cap these off and restore the cut. Where are the
duals to the two disks? Simply take the other slope in
Figure~\ref{fig:slope}, once on each face. Thus the two disks form a
complete system.

\subsection{Destabilizing the quotient}\label{sec:rec}
For the last five destabilizations of \(Q\) we will only need to know
which curves intersect, and how many times. Recall that the
\emph{intersection graph} has a vertex for each curve and an edge for
each intersection. Two intersections of the same pair already give a cycle.

\begin{lemma}\label{forest}
Let \(X\) be a closed four-manifold with \(b_1(X)=0\).
If the intersection graph of a trisection diagram of \(X\) is a
forest, the trisection destabilizes to genus \(0\).
\end{lemma}
\begin{proof}
The curve classes span \(H_1(\Sigma;\mathbb Q)\), since the quotient
by their span is \(H_1(X;\mathbb Q)=0\). Thus no vertex is isolated, as
each curve is nonseparating.

In positive genus choose a leaf \(u\) with
neighbor \(v\). Since \(u\) misses the third system, it bounds a disk
in the ball obtained by cutting the third handlebody along its disks.
It separates the two copies of some disk, for otherwise it would
separate \(\Sigma\). Replacing that disk by the one bounded by \(u\)
gives a common meridian with dual \(v\), so we can
destabilize~\cite[Proposition~3.9]{MSZ}. The surviving curves miss \(u\),
hence compression along \(u\) leaves a forest. Now proceed by induction.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{standard}]
For the identity filling of~\ac{Lemma~2.15} the two meridians are
\(m_+,m_-\) for every choice in~\ac{Definitions~2.6 and~2.12}, by
Sections~\ref{sec:product} and~\ref{sec:sectors}. Starting with
Figure~\ref{fig:Q}, we destabilize along common meridians of \(A,B\),
then \(A,D\), \(B,D\) and \(A,D\), in this order
(see Section~B.2 of the supplement).
This gives the following \((5;2,1,2)\) diagram.
\begin{center}
\resizebox{.97\linewidth}{!}{%
\begin{tikzpicture}[x=.80cm,y=.80cm,>=Stealth,line cap=round,line join=round,
  A/.style={draw=blueA,line width=1.5pt},
  D/.style={draw=amber,line width=1.5pt},
  scr/.style={circle,fill=white,draw=redB,line width=1.15pt,text=redB,font=\small,minimum size=8.8mm,inner sep=0pt},
  ax/.style={postaction={decorate},decoration={markings,mark=at position #1 with {\arrow{Stealth[length=5pt,width=4.2pt]}}}},
  blue/.style={font=\large,text=blueA,inner sep=1.7pt},
  gold/.style={font=\large,text=amber,inner sep=1.7pt}]
\foreach \x/\y/\val in {0/0/-1,2.25/0/3,4.45/0/5,7.25/0/-5,9.65/0/-2,12.6/0/2,15.45/0/-3,18.55/0/1,4.45/2.75/-4,7.25/2.75/4}{
 \node[scr] (b\val) at (\x,\y){$\ifnum\val>0+\fi\val$};}
\draw[A,ax=.55](b-1)--(b3)node[blue,midway,above=2pt]{$a_1$};
\draw[D,ax=.55](b3)--(b5)node[gold,midway,below=2pt]{$d_3$};
\draw[D,ax=.57](b5.32) to[out=32,in=148] node[gold,midway,above=1pt]{$d_5$}(b-5.148);
\draw[A,ax=.55](b-5.212) to[out=212,in=-32]node[blue,midway,below=1pt]{$a_5$}(b5.-32);
\draw[D,ax=.54](b-4)--(b5)node[gold,midway,left=2pt]{$d_4$};
\draw[D,ax=.24](b-5)--(b4)node[gold,pos=.27,right=2pt]{$d_4$};
\draw[A,ax=.34] (7.25,2.75) ++(0:1.06) arc(0:-360:1.06);
\node[blue]at(8.75,2.75){$a_4$};
\draw[D,ax=.48](b-5)--(b-2)node[gold,midway,below=2pt]{$d_3$};
\draw[A,ax=.29](b2)--(b-2)node[blue,pos=.28,above=1pt]{$a_2$};
\draw[D,ax=.24](b2)--(b-3)node[gold,pos=.77,below=2pt]{$d_3$};
\draw[A,ax=.27](b-3)--(b1)node[blue,pos=.23,above=2pt]{$a_1$};
\draw[D,ax=.81](21.60,0) arc[start angle=0,end angle=-360,x radius=5.35,y radius=3.06];
\node[gold]at(15.55,3.52){$d_2$};
\draw[A,ax=.27](20.61,0) arc[start angle=0,end angle=-360,x radius=3.28,y radius=2.15];
\node[blue]at(17.33,2.60){$a_3$};
\draw[D,ax=.71](19.67,0)arc(0:-360:1.12);
\node[gold]at(18.55,1.58){$d_1$};
\foreach \x/\y in {7.25/1.69,10.90/0,14.05/0,17.43/0}\fill[ink] (\x,\y)circle(.078);
\end{tikzpicture}
}
\par\smallskip
\begin{tikzpicture}[x=1.64cm,y=1.08cm,
  vertex/.style={circle,thick,minimum size=6.6mm,inner sep=0pt,fill=white},
  a/.style={vertex,draw=blueA,text=blueA,fill=blueA!4},
  b/.style={vertex,draw=redB,text=redB,fill=redB!4},
  d/.style={vertex,draw=amber,text=amber,fill=amber!4}]
\foreach \c/\i/\x/\y in
 {d/1/0/0,a/1/1/0,b/3/2/0,d/3/3/0,b/5/4/0,d/4/5/0,b/4/6/0,
  b/1/1/-1,d/2/1/1,a/2/2/1,b/2/3/1,d/5/4/1,a/3/3/-1,a/5/4/-1,a/4/5/-1}
 \node[\c] (\c\i) at (\x,\y) {$\c_{\i}$};
\foreach \u/\v in
 {d1/a1,a1/b3,b3/d3,d3/b5,b5/d4,d4/b4,a1/b1,d2/a2,a2/b2,b2/d3,d3/a3,b5/d5,b5/a5,d4/a4}
 \draw[slate,line width=.85pt] (\u)--(\v);
\end{tikzpicture}

\captionof{figure}{The genus-\(5\) diagram and its intersection graph.
Cut along the \textcolor{redB}{red} \(b_i\) and match the incident
curves on \(+i\) and \(-i\). The dots mark the intersections of
the \(a_i\) with the \(d_j\).}\label{fig:five}
\end{center}

Pairing \(a_2,a_5,d_3,d_4,a_1\) with \(b_2,b_5,b_3,b_4,b_1\) in the
indicated orders gives a lower triangular matrix with diagonal entries
\(\pm1\). Since the \(b_i\) span a primitive Lagrangian, these ten
classes generate \(H_1(\Sigma_5;\Z)\). Thus \(H_1(Q;\Z)=0\), which
we need only to rule out isolated vertices in Lemma~\ref{forest}.

The geometric duals can be read off the tree in Figure~\ref{fig:five}.
First \(b_1\) is parallel to \(d_1\) and dual to \(a_1\).
After removing this triple, take \(d_2,a_3,a_4,a_5\) successively as
leaves with duals \(a_2,d_3,d_4,b_5\), respectively. We are left with
the empty diagram on \(S^2\), proving \(Q\cong S^4\).
\end{proof}
\clearpage

\subsection{A Kirby diagram for \texorpdfstring{\(X_1\)}{X1}}\label{sec:kirby}
We now read Figure~\ref{fig:X} in the cyclic order \(B,C,A\).
The pair \(B,C\) gives a Heegaard splitting of \(\Y{3}\), and the
blue curves are the attaching circles of the \(2\)-handles with
their surface framings (see~\cite[p.~3104]{GK} and~\cite[\S3]{Kep}).

\definecolor{K1}{HTML}{20649C}
\definecolor{K2}{HTML}{B22C46}
\definecolor{K3}{HTML}{0D7C60}
\definecolor{K4}{HTML}{7547A7}
\definecolor{K5}{HTML}{B05B03}
\definecolor{K6}{HTML}{424C54}
\newcommand{\Kkey}[1]{\hyperlink{component#1}{\textcolor{K#1}{\rule[.4ex]{1.6em}{1.2pt}\enspace\(K_{#1}\)}}}
\enlargethispage{.85\baselineskip}
\begin{center}
\hypertarget{linkplate}{}%
\makebox[.83\linewidth][s]{\Kkey{1}\hfill\Kkey{2}\hfill\Kkey{3}\hfill
\Kkey{4}\hfill\Kkey{5}\hfill\Kkey{6}}\par\smallskip
\makebox[\linewidth][c]{\includegraphics[page=1,width=1.03\linewidth]{kirby-panels.pdf}}
\captionof{figure}{The Kirby diagram of \(X_1\). Count from the triangle,
clockwise above and counterclockwise below. Match equal slots in each
column without twisting. Add \((-1,0,0,-1,-1,-2)\) to the blackboard
framings of \(K_1,\ldots,K_6\), respectively.}\label{fig:kirby}
\end{center}

\begin{proof}[Proof of Corollary~\ref{cor:kirby}]
By handleslides within the cut systems and isotopies we put the
pair \(B,C\) in standard position. Write
\(\widehat B,\widehat C,\widehat A\) for the resulting systems,
numbered as on page~3 of the verification tables. At each of the \(613\) disk
replacements we check that the new curve misses its old system and
that the surface cut along the new system is connected. The curves
\(\widehat B_i\) and \(\widehat C_j\) are disjoint except for
the six dual pairs
\[
 (i,j)=(1,9),\ (3,4),\ (4,5),\ (5,6),\ (7,8),\ (8,1).
\]
The three curves \(\widehat B_9,\widehat B_2,\widehat B_6\) bound disks
on both sides. Cutting along them gives the pairs of feet
\((a,a')\), \((b,b')\), \((c,c')\), respectively.

\clearpage
\setlength{\abovedisplayskip}{5pt}
\setlength{\belowdisplayskip}{5pt}
We first attach \(2\)-handles along the six curves
\[
 (K_1,K_2,K_3,K_4,K_5,K_6)=
 (\widehat A_1,\widehat A_7,\widehat A_9,\widehat A_6,\widehat A_8,\widehat A_5).
\]
Let \(M\) be the boundary of the resulting \(4\)-manifold.
The surface framings let us compress \(\Sigma_9\) along the six curves
in \(M\). On the \(\widehat C\)-side we have attached six \(3\)-dimensional
\(2\)-handles.

The remaining curves \(\widehat A_2,\widehat A_3,\widehat A_4\)
form a zero-framed unlink in \(M\). In the basis dual to the
\(\widehat C\)-disks, their words lie in the normal closure of the six
attaching words (verification tables, p.~3). They are thus null-homotopic
on the compressed side. By Dehn's lemma and an innermost circle argument
they bound disjoint disks there, with the surface framings.

With all nine \(2\)-handles the trisection gives six \(3\)-handles
and a \(4\)-handle~\cite{GK}. Thus \(M\mathbin{\#}(\Y{3})\cong\Y{6}\),
so \(M\cong\Y{3}\) by prime decomposition. We can cap off so that
the three \(2\)-handles on the unlink cancel with three \(3\)-handles.
By the theorem of Laudenbach and Po\'enaru~\cite{LP} this choice of
capping does not change the diffeomorphism type.

Finally, to draw the link we replace a punctured torus about each
dual pair \(\widehat B_i,\widehat C_j\) by a disk. The strands parallel
to \(\widehat C_j\) pass over those parallel to \(\widehat B_i\).
Following the surface push-offs through the isotopy gives the framings
in Figure~\ref{fig:kirby}.
\end{proof}

\newcommand{\Kpart}[2]{\begin{minipage}[t]{.326\linewidth}
\centering\hypertarget{component#1}{}%
\includegraphics[page=#2,width=\linewidth]{kirby-panels.pdf}\par
\hyperlink{linkplate}{\textcolor{K#1}{\(K_{#1}\)}}\end{minipage}}
\begin{center}
\smallskip\Kpart{1}{2}\hfill\Kpart{2}{3}\hfill\Kpart{3}{4}\par\bigskip
\Kpart{4}{5}\hfill\Kpart{5}{6}\hfill\Kpart{6}{7}
\captionof{figure}{The six attaching circles of Figure~\ref{fig:kirby}
drawn separately.}\label{fig:components}
\end{center}

\enlargethispage{1.25\baselineskip}
\begin{remark}
Canceling the three \(1\)-handles against three \(2\)-handles would leave a link
in \(S^3\) with surgery \(\Y{3}\), as seen by turning the \(3\)- and \(4\)-handles
upside down. If it slid to the zero-framed unlink, even after adding distant
zero-framed unknots, all the \(2\)-handles could be canceled against
\(3\)-handles~\cite{LP}, giving \(S^4\).

Let \(W\) be the union of the handles of index at most two in Figure~\ref{fig:kirby}.
Adding the three \(3\)-handles gives \(X_1^\circ=X_1\setminus\operatorname{int}B^4\).
Both have connected boundary and are simply connected by Section~\ref{sec:pi}.
By Trace's theorem~\cite[Theorem~2]{Trace}, \(W\) embeds smoothly in \(S^4\)
if and only if \(X_1^\circ\) does. If \(X_1\) is exotic, this would give
an embedded \(S^3\) in \(S^4\) with \(X_1^\circ\) an exotic ball on one side.
\end{remark}
\clearpage
\section{Simple connectivity from the Kirby diagram}\label{sec:pi}
\begingroup
\setlength{\arraycolsep}{4.5pt}
\setlength{\abovedisplayskip}{5pt}
\setlength{\belowdisplayskip}{5pt}
\setlength{\abovedisplayshortskip}{2pt}
\setlength{\belowdisplayshortskip}{3pt}
\newcommand{\act}{\mathbin{\cdot}}
\newcommand{\ttw}[1]{\texttt{#1}}
\newcommand{\gp}[1]{\langle #1\rangle}
\newcommand{\ii}[2]{L[#1,#2]}
For the moment forget how we arrived at Figure~\ref{fig:kirby}.
All we need to read off the diagram is how the six attaching circles
run through the three \(1\)-handles.

\begin{proposition}
The closed \(4\)-manifold given by Figure~\ref{fig:kirby} is a homotopy \(4\)-sphere.
\end{proposition}

\begin{proof}
Call this manifold \(N\). Since \(\chi(N)=1-3+6-3+1=2\), it suffices
to show that \(\Gamma=\pi_1(N)\) is trivial. Indeed, Poincar\'e duality and
the universal coefficient theorem then give \(H_2(N;\Z)=0\). Collapsing
the complement of an open ball gives a degree-one map \(N\to S^4\),
hence a homotopy equivalence by Whitehead's theorem.

Read a passage through a \(1\)-handle from a primed foot to its mate
as a lower-case letter and use capitals for inverses. By van Kampen,
\(\Gamma\) has generators \(\mathtt a,\mathtt b,\mathtt c\) and relators
\begin{center}
\begin{tabular}{@{}rl@{}}
$K_1$&\ttw{aBCBabbCBcAbbCaBAbbcBAcBcaC}\\
$K_2$&\ttw{cACbCabCBcAbbcBBAbcbACaBBabcBBAbcbAC}\\
$K_3$&\ttw{cACbaCBBcbA}\\
$K_4$&\ttw{cACaBBabCaBAbcbA}\\
$K_5$&\ttw{aBAbbcBBAbcBAbBaCAbbAcaBCBabbCBbCaBAbcAbbcBBAbcbC}\\
$K_6$&\ttw{BAbcaCBBBabAcBAbbcACbCa}
\end{tabular}
\end{center}
The exponent sums of $K_3,K_2,K_5$ give the rows $(-1,0,0),(-3,2,1),(-3,3,1)$ of a matrix of determinant $1$.
Thus $\Gamma$ is perfect. We will show that it is solvable.

\sub{Changing generators}
The point of the change of generators is to exhibit two commuting
subgroups and to control their conjugates. There are three words
\(a,x,z\) in the foot letters which generate \(\Gamma\) and satisfy
the relations below. We keep the convention on inverses. Put
\[
 y=xAZaX,\quad g=y^{-2},\quad h=z^{-2},\quad b=Xax,\quad
 v=bH,\quad u=av,\quad e=u^2G,\quad w=zAhgx .
\]
Write $\mathcal U=\gp{a,u}$, $\mathcal V=\gp{g,h}$ and $\mathcal A=\gp{\mathcal U,\mathcal V}$. Conjugation of a tuple is taken entrywise. Then
\begin{align*}
 [\mathcal U,\mathcal V]&=1,\quad [b,e]=1,\quad xhX=G,\quad xeX=a^2GHg,\\
 z(a,u)Z&=(uh,aH),\qquad y(a,u)Y=(A,au),\qquad
 w(b,u,e)W=(uh,vgh,hu^2).
\end{align*}
One longer relation will allow us to control the conjugates. Its two factors share a subword $T$.
\[
 PD=1,\qquad
 \begin{aligned}
 T&=UgB\,X\,GHa\,Z\,a\,X,\\
 P&=y\,T\,u^2h\,x\,A\,y,\qquad
 D=T\,U\,z\,Ahg\,x\,A^2hg\,x\,bA.
 \end{aligned}                                                    \tag{1}\label{eq:disk}
\]
The computer-assisted step is to verify the epimorphisms
\[
 \Gamma\longleftarrow G_9\longleftarrow G_{21}
 \longleftarrow\overline G_{21}\longleftarrow G_{275}
 \longleftarrow G_{25}\longleftarrow G_{12}\longleftarrow G_3 .
\]
The subscripts count generators, and \(G_3\) has the presentation on
\(a,x,z\) above, through~\eqref{eq:disk}. For each arrow we write the new
generators in the old ones, check that they generate and derive the new
relations (verification tables, p.~7). Observe that we can afford to drop
relations along the way. The rest of the proof is by hand.

\sub{The derived subgroup of $\mathcal A$}
Let us first use $[b,e]=1$. We have $1=[vh,u^2G]=[v,u^2][h,G]$, so both
commutators lie in $\mathcal U\cap\mathcal V\subseteq \mathrm Z(\mathcal A)$.
Now $[h,G]$ normally generates $\mathcal V'$, so $\mathcal V'\subseteq\mathcal U'$
and $\mathcal A'=\mathcal U'$.

As $v=a^{-1}u$, the commutator $[u^2,a]$ is also central in $\mathcal A$.
Conjugating by $z$, we see that $[a^2,u]$ commutes with $uh,aH$, hence with $u,a$.
Thus $a^2,u^2$ lie in the second center of $\mathcal U$. Modulo this
center we get a quotient of the infinite dihedral group, so $\mathcal U$ is solvable.

Conjugation by $y$ preserves $\mathcal U$ since $A,au$ generate $\mathcal U$.
Conjugation by $z$ interchanges $a,u$ up to powers of $h$, which commute
with $\mathcal U$ and disappear in commutators. Thus both normalize $\mathcal U'$.
Moreover $w$ takes
$\gp{b,u,e}=\gp{vh,u,g}$ onto $\gp{uh,vgh,hu^2}=\gp{u,h,vg}$.
To see the last equality, recover $u$ from $hu^2$ and $uh$, then $h$ and $vg$.
Both subgroups lie in $\mathcal A$ and have derived group $\mathcal U'$.
Indeed $\mathcal U=\gp{u,v}$, and replacing $v$ by $vh$ or $vg$ in any
commutator word in $u,v$ leaves its value unchanged.
Thus $w$ normalizes $\mathcal A'$. Since $w=zAhgx$ and $\mathcal A$ normalizes $\mathcal A'$, so does $x$.
Thus $\mathcal A'$ is solvable and normal in $\Gamma$.

In \(\Gamma/\mathcal A'\) we will find an abelian normal subgroup \(L\)
containing the image of \(\mathcal A\), with cyclic quotient.
\clearpage
\sub{An abelian normal subgroup}
Work in $\Gamma/\mathcal A'$, using additive notation in abelian subgroups. Write $t\act p=tpt^{-1}$ and
denote the actions of $x,y,z$ by $\sigma,\eta,\zeta$, respectively.
Set $u_i=\sigma^iu$ and $\ii ij=\gp{\sigma^k\mathcal A\mid i\leq k\leq j}$. Then
\[
\begin{array}{c|ccc}
 &a&g&h\\ \hline
 \sigma &u_1-a-g&2u_1-2a+h&-g\\
 \sigma^{-1}& b&-h&g+2b-2u
\end{array}
\qquad
\begin{aligned}
 b&=u-a+h,\\
 \zeta(a,u,h)&=(u+h,a-h,h),\\
 \eta(a,u,g)&=(-a,u+a,g).
\end{aligned}                                                    \tag{2}\label{eq:conj}
\]
Indeed $\sigma b=a$, $\sigma h=-g$ and $\sigma(2u-g)=2a-h$, so $a,g,h\in \sigma\mathcal A$.
By \eqref{eq:conj}, for $i\leq0\leq j$ the group $\ii ij$ is generated by $\mathcal A$ and the
$u_k$ in the interval.

\sub{Three consecutive translates commute}
To see that $\ii01$ is abelian, it suffices to check that $u,u_1$
commute, since $a,g,h\in\sigma\mathcal A$. Write $w=tx$, with $t=zAhg$.
Then $t\act u=a-h$ and $t\act u_1=w\act u=b+g$ both lie in $\mathcal A$.

We now have $\zeta u_1=b+g$. As $\zeta b=-b$ and $z^2=H$,
we get $\zeta g=u_1+b$. Moreover
\[
 \zeta u_{-1}=\sigma^{-1}\eta u=u_{-1}+b .
\]
Indeed $Xyx=AZa$, so $\sigma^{-1}\eta u=(AZa)\act u_{-1}$. Both $u_{-1}$ and
$\sigma^{-1}\eta u$ centralize $\mathcal A$, and $z^2=H$. This gives the equality.
Hence $\zeta$ preserves $\ii{-1}1$ and acts there as an involution.
Since $\ii{-1}1$ centralizes $\mathcal A$, we have $\eta=\sigma\zeta \sigma^{-1}$ on $\ii02$.
In particular $\eta \sigma(b+g)=u_2$. Since $\sigma(b+g)\in\sigma\mathcal A$ commutes with $u$,
$u_2$ commutes with $\eta u=u+a$. It commutes with $a\in \sigma\mathcal A$ as well, since $\ii12$ is abelian.
This proves that $\ii02$ and all its translates are abelian.

\sub{One element, two conjugations}
How do we get beyond three translates? Apply~\eqref{eq:disk} to
$e=2u-g$. In computing $D\act e=P^{-1}\act e$ we list the letters in
the order in which they act, from right to left.
\[
\begin{array}{c|c|l}
 &\text{letters}&\text{result}\\ \hline
 D & xxzXZX &4a-2g-4h-u_{-2}+u_{-1}-u\\
 P^{-1}&YxzxXY&a+2g-u_2
\end{array}                                                       \tag{3}\label{eq:first}
\]
Each intermediate value lies in $\ii{-2}0$, $\ii{-1}1$ or $\ii02$.
These centralize $\mathcal A$, so we skip its letters. We use $\zeta^{\pm1}$ on $\ii{-1}1$
and $\eta^{\pm1}$ on $\ii02$, where both actions square to the identity.
For instance, the first two $x$'s in the top row give $2a-h$, then $2u_1-2a-g$.
The two rows of \eqref{eq:first} have the same value. All terms except $u_2$ belong to
the abelian group $\ii{-2}0$. Solving for $u_2$ there gives
\[
                 u_2=u_{-2}-u_{-1}+u-3a+4g+4h .                  \tag{4}\label{eq:shift}
\]
In particular $u_2$ commutes with $u_{-1}$. Thus $\ii{-1}2$ is abelian,
and solving \eqref{eq:shift} at either end gives
\[
   L=\ii{-2}1=\ii{-1}2.
\]
The two intervals differ by a shift of one, so $\sigma L=L$.

To locate $\eta u_{-1}$, use $P\act e=D^{-1}\act e$, stopping just
short of the final $y$ on the left.
\[
\begin{array}{c|c|l}
 y^{-1}P & yxXZX &-a-g+h+u_{-1}+2u\\
 D^{-1}&xzxZXX&3a-g-4h+u_{-2}-2u_{-1}-u
\end{array}
\]
Applying $\eta$ to the first row gives the second, so
$\eta(-a-g+h+u_{-1}+2u)\in L$. Since $\eta$ preserves $\ii02$, we get
$\eta u_{-1}\in L$. Now $L=\gp{u_{-1},\ii02}$ and $y^2=G\in L$, so $\eta L=L$.
Finally $y=xAZaX$ gives invariance under $z$ as well. Thus $L$ is normal.

\sub{The last quotient}
Modulo \(L\) we have \(z^2=1\) and \(y=xzX\). Put \(r=xz\), \(s=zx\).
Reading \(PD\) from the \(z\) in \(D\), omitting letters in \(\mathcal A\)
and substituting for \(y\), we get
\[
  1=zxxyXZXxyXZX=srsRSrSRR .
\]
Conjugating by \(z\) interchanges \(r,s\). Allowing this and inversion,
multiply cyclic conjugates of the relators at hand and cyclically reduce.
\[
\begin{array}{rcl}
 SRssrSrsR\cdot rSRRsrsRS&\longrightarrow& SRssrSRsrsRS\\
 rsRSSrssrSRS\cdot sRSSrsrSR&\longrightarrow&SrssrSRRSSr\\
 RsRssrrsRSS\cdot ssrSRRSrSrr&\longrightarrow&sRsrSr\\
 sRsrSr\cdot RRsrsRSrS&\longrightarrow&s .
\end{array}
\]
Thus \(s=1\), whence \(x=z\), and the quotient is cyclic.
It follows that \(\Gamma\) is solvable. Being perfect, it is trivial.
\end{proof}
\endgroup
\clearpage
\section{Identifying the four-manifolds}\label{sec:proof}
Let us go back to the surgery on \(F\). For Theorem~\ref{main} we want
a single Heegaard splitting of a level in its complement that works
for both fillings. We first locate \(F\) in the quotient of~\ac{\S2} and
identify the two slopes on the boundary of its tubular neighborhood.

\subsection{The torus and the two slopes}\label{sec:product}
In~\ac{Figure~2} a circle bundle lies over a twice-punctured torus.
The base reflection exchanges the punctures and fixes a single oval.
We write \(t\) for the argument of the fiber coordinate \(t_1\).
In the notation of~\cite{K} the two faces carrying the oval are
\(H_2,H_3\), called \(23,13\) in~\cite{AC}.
The coordinate changes are given in Sections~A.1 and~A.2 of the supplement.

The quotient of the twice-punctured torus by the reflection is a
punctured M\"obius band \(N\). Indeed, it has Euler characteristic
\(-1\) and two boundary components, one coming from the oval and
one from the pair of punctures. Since the involution also reverses
the transverse interval, this part of \(Q\) is \(S^1_t\times J\),
where \(J\) is the orientable interval bundle over \(N\), rounded
along the oval. In the normal coordinate
\((n+ih)^2\) of~\ac{Proposition~2.13 and Lemma~2.15}, \(n\) measures
displacement from the oval and \(h\) measures height. Rounding puts the
oval just inside \(J\) as a curve \(c\), and \(F=S^1_t\times c\).

\begin{center}
\begingroup
\centering
\begin{tikzpicture}[x=4.55cm,y=4.55cm,>=Stealth,
    line cap=round,line join=round,
    side/.style={line width=.48pt,draw=slate},
    disk/.style={line width=.95pt,draw=violetR},
    mer/.style={line width=1.28pt,draw=amber},
    lon/.style={line width=1.14pt,draw=blueA},
    lab/.style={font=\small,inner sep=1pt}]
\foreach \u/\F/\argu in {0/2/y,1.39/3/y'}{
\begin{scope}[shift={(\u,0)}]
  \fill[ink!2](-.5,-.155) rectangle (.5,.845);
  \draw[side](-.5,-.155) rectangle (.5,.845);
  \draw[side,fill=white](-.09,-.09)rectangle(.09,.09);
  \node[slate,font=\scriptsize]at(0,0){$1$};
  \foreach \t in {-.155,.845}
      \draw[side,->] (.327,\t)--(.403,\t);
  \foreach \s in {-.5,.5}
      \draw[side,->] (\s,.585)--(\s,.675);
  \node[ink,lab] at(0,.914){$H_{\F}$};
  \node[slate,lab]at(-.575,.35){$\argu$};
  \node[slate,lab]at(0,-.21){$x$};
\end{scope}}
\draw[disk] (.09,.034)--(.25,.034)--(.25,.25)--(-.25,.75)--(-.25,.845)
 (-.25,-.155)--(-.25,-.034)--(-.09,-.034);
\draw[disk] (-.09,.034)--(-.25,.034)--(-.25,.25)--(-.5,.515)
 (.5,.515)--(.25,.75)--(.25,.845) (.25,-.155)--(.25,-.034)--(.09,-.034);
\draw[lon] (.028,.09)--(.028,.25)--(-.472,.75)--(-.472,.845)
 (-.472,-.155)--(-.472,.25)--(-.5,.278)
 (.5,.278)--(.028,.75)--(.028,.845) (.028,-.155)--(.028,-.09);
\draw[lon,->](-.155,.433)--(-.245,.523);
\draw[lon,->](.205,.573)--(.125,.653);
\node[lab,violetR] at(.066,.496){$\partial a$};
\node[lab,blueA]at(-.4,.603){$b$};
\begin{scope}[shift={(1.39,0)}]
 \foreach \i in {-1,1} \foreach \j in {-1,1}
   \draw[disk](.09*\i,.034*\j)--(.5*\i,.034*\j);
 \draw[lon](-.028,.09)--(-.028,.845) (-.028,-.155)--(-.028,-.09);
 \draw[lon,->](-.028,.55)--(-.028,.655);
 \draw[mer](-.5,.397)--(.5,.397);
 \draw[mer,->](.17,.397)--(.28,.397);
 \fill[ink](-.028,.397)circle[radius=1.55pt];
 \node[lab,amber]at(.30,.465){$m$};
 \node[lab,blueA]at(.033,.65){$b$};
 \node[lab,violetR]at(.312,.105){$\partial a$};
\end{scope}
\end{tikzpicture}
\par\vspace{-2pt}
\captionof{figure}{The curves on \(\partial J\) in the coordinates of
Section~A.2 of the supplement. Identify opposite sides of each square and
match the two central holes by a half-turn. Cutting along
\textcolor{violetR}{\(\partial a\)} and capping the two cuts leaves
a torus with \am{\(m\)} and \textcolor{blueA}{\(b\)} meeting at the dot.
The small displacements have been enlarged.}\label{fig:oval}
\endgroup
\end{center}

Where do we see a tubular neighborhood of \(F\) in this picture?
Take a properly embedded arc in \(N\) going once through the crosscap,
with both ends on the boundary component away from the oval. Its preimage
in \(J\) is a disk \(a\). The two lifts of the arc join along the outer
seam of \(H_3\) to give the violet curve \(\partial a\) in Figure~\ref{fig:oval}.

Cutting \(N\) along the arc gives an annulus, so cutting \(J\) along \(a\)
gives a solid torus \(V\). Since \(c\) is parallel to a boundary circle
of the annulus, it is a core of \(V\). Thus cutting \(S^1_t\times J\)
along \(S^1_t\times a\) gives precisely the desired \(S^1_t\times V\).

For the meridian disk of \(V\), simply lift a spanning arc of the annulus.
Let us take the radial arc from the outer seam of \(H_3\) to the oval.
Its double is the horizontal curve \(m\) in Figure~\ref{fig:oval}.

To check its orientation use~\ac{(2.9)} on
face \(13\). With \(Z\) the local logarithmic base coordinate and
\(q=e^{-L}\), this reads
\[
  w=\frac{2\overline{X(e^Z)}-q^2}{2\overline{X(e^Z)}+q^2},
  \qquad X(u)=\frac{2(u-1)}{u+1}.
\]
Thus \(|w|<1\) corresponds to \(\Re Z>0\), the side \(n>0\).
Increasing \(\log|w|\) crosses the fold from \(n>0\) to \(n<0\).
A small detour in \(h>0\) runs counterclockwise through a half-turn
in \(n+ih\), hence once positively in its square.

For \(b\), push the oval off at \(h=0\) and keep \(t\) fixed.
The positive direction crosses \(H_2\) twice with increasing base angle,
as in~\ac{Definition~2.12}. The squared normal coordinate stays on the
positive real ray, and there is no winding in the circle fiber.
Thus \((m,b)=(z,\delta)\) in the notation of~\ac{\S2.7}.

We can now read off the two slopes in Figure~\ref{fig:slope}.
The identity filling kills \(m\). For \(X_1\) the second column of the
gluing matrix in~\ac{Definition~2.17} gives \(-b+3m\), or \(b-3m\)
up to orientation.

\clearpage

\subsection{A common genus-21 trisection surface}\label{sec:sectors}
We use the Heegaard--Kirby description of trisections due to
Meier, Schirmer and Zupan~\cite[\S4]{MSZ}. See also Aranda and
Moeller~\cite{AM} for torus surgeries via trisections.

How far can we go without choosing the slope \(s\)? Turn the usual
handle decomposition of \(T^2\times D^2\) upside down. The filling
then adds a single \(2\)-handle, two \(3\)-handles and a \(4\)-handle. The attaching circle is \(s\) on the torus
\(\partial V\) at fixed \(t\), with the framing induced by this torus.
Thus it suffices to keep track of the framed curve \(s\), by
Laudenbach and Po\'enaru~\cite{LP}.

Starting at the boundary of the truncated complement in~\ac{\S2},
attach the \(1\)-handles coming from the face identifications and
nine fixed \(2\)-handles \(E\), including the one along \(\partial a\).
Call the resulting level \(M_E\). So far we have made no use of \(s\).

On either side of \(M_E\)
there is a collection of \(2\)-handles followed by a cap, a
\(4\)-dimensional \(1\)-handlebody of rank seven turned upside down.
We describe these caps in Section~\ref{sec:caps}.

Let \(P\) be a regular neighborhood of \(m\cup b\) in the torus of
Figure~\ref{fig:oval}. The point of keeping \(P\) is that it carries
both slopes. We choose the Heegaard splitting \(M_E=G_*\cup_{\Sigma_{21}} H_*\)
so that \(H_*\) is a boundary connected sum of \(P\times[-1,1]\)
and nineteen solid tori.

The lower attaching link
\(L_-\) consists of the cores of five of these solid tori. The upper
link \(L_+(s)=L_+^0\cup\{s\}\) consists of the cores of eight others
together with \(s\subset P\times\{0\}\). The remaining six solid tori
are disjoint from both links.

Write \(H_*(L)\) for surgery on \(L\) in \(H_*\). Turning over the five
lower \(2\)-handles gives the link of surgery duals \(L_-^*\).
From the lower cap to the upper one the boundaries change by
\[
 G_*\cup H_*(L_-)
       \ \xrightarrow{\ L_-^*\ }\ M_E\
       \xrightarrow{\ L_+(s)\ }\ G_*\cup H_*(L_+(s)).
\]
The first surgery restores \(H_*\) and is disjoint from \(L_+(s)\).
Thus the entire attaching link \(L_-^*\cup L_+(s)\) lies in
\(H_*(L_-)\). Both ends of the cobordism are diffeomorphic to \(\Y{7}\).

The exterior of this link in \(H_*(L_-)\) is a compression
body. Indeed, thirteen components are cores of distinct solid torus
summands. Cutting \(P\) along an essential arc missing \(s\) exhibits
\(s\) as one more such core. Drilling out the fourteen cores leaves
torus collars joined by \(1\)-handles. Hence we have a
\((21;7,14,7)\) Heegaard--Kirby diagram of \(W(s)\), giving a
\((21;7,7,7)\) trisection by~\cite[Proposition~4.2]{MSZ}.
\begin{center}
\smallskip%
\begingroup\centering
\begin{tikzpicture}[x=1cm,y=1cm,line join=round,font=\small]
 \fill[blueA!4](-5.55,0) rectangle(5.55,1.01);
 \fill[violetR!6](-3.2,-1.1) rectangle(3.2,0);
 \draw[slate,thin](-5.55,-1.1)rectangle(5.55,1.01);
 \draw[redB,line width=1.15pt](-3.2,-1.1)--(-3.2,0)--(0,0);
 \draw[greenC,line width=1.15pt](3.2,-1.1)--(3.2,0)--(0,0);
 \draw[blueA,line width=1.15pt](0,0)--(0,1.01);
 \fill[ink](0,0)circle[radius=1.9pt];
 \node[ink,anchor=south west,inner sep=3pt] at (0,0){$\Sigma_{21}$};
 \node[blueA,left]at (0,.64){$G_*$};
 \node at(-2.83,.55){lower cap and collar};
 \node at(2.83,.55){upper cap and collar};
 \node at(0,-.51){$H_*\times[-1,1]$ with the $14$ two-handles};
 \node[redB] at (-4.38,-.52){$H_*(L_-)$};
 \node[greenC] at (4.37,-.52){$H_*(L_+(s))$};
\end{tikzpicture}
\par\vspace{1pt}
\captionof{figure}{The three sectors of the surgery trace with its caps.
The three arms are the pairwise intersections, with product collars
suppressed. The right arm depends on \(s\).}\label{fig:trace}
\endgroup%
\smallskip
\end{center}

In Figure~\ref{fig:trace} choose disk systems \(A_{21}\) for \(G_*\)
and \(B_{21}\) for \(H_*(L_-)\). On the upper side let \(R_{19}\)
consist of the meridians of the nineteen solid tori, using the framed
parallel of each surgered core. Section~\ref{sec:local} gives the last
two meridians \(s_+,s_-\). Thus
\[
 W(s)\ \longleftrightarrow\ \big(\Sigma_{21};A_{21}, B_{21}, R_{19}\cup\{s_+,s_-\}\big).
\]

Omitting the two slope curves in the homology calculation gives
\(\Z\), with \([m]=1\) and \([b]=4\) (verification tables, p.~1).
Thus \(b+3m\) would give \(\Z/7\). This checks the sign but cannot
detect a turn in the circle fiber, which dies in the exterior~\ac{Remark~3.12}.

\begin{remark}
The genus-\(21\) trisection of \(Q\) also gives a convenient bridge
position for \(F\). On a parallel copy of \(F\), cut along \(b\) and
the \(t\)-circle through \(m\cap b\). Draw a diagonal of the resulting
square and take a small disk about the common vertex. The disk and
the two truncated triangles give one trivial disk in each sector
and three bridges in each handlebody (verification tables, p.~6).

By Meier and Zupan~\cite[Proposition~13]{MZ} this trisection lifts
to a balanced \((44;14,14,14)\) trisection of the double cover
\(Y\) studied by Kronheimer~\cite{K}. Indeed, the central surface is the double cover of \(\Sigma_{21}\)
branched at six points. Applying the construction of Baykur and
Saeki~\cite{BS} gives a directed broken Lefschetz fibration on \(Y\)
with connected fibers, highest genus \(46\) and \(94\) Lefschetz
critical points.
\end{remark}
\clearpage
\subsection{The two caps}\label{sec:caps}
The involution on \(Y\) interchanges two copies of an arrangement
complement. In the quotient we therefore have one copy, with the
boundary identifications of~\ac{\S2}. Let \(U\) be its compact core.
In the pencil coordinates \((z,v)\) of Kronheimer~\cite[\S5]{K}, the
four points deleted from a regular fiber are \(0,1,z,z+1\). The five
disks giving the lower attaching link can all be seen over the real axis.
\begin{center}
\begingroup
\centering
\begin{tikzpicture}[x=1.87cm,y=.79cm,>=Stealth, line cap=round,line join=round,
 cut/.style={color=ink,line width=.58pt},
 lev/.style={color=blueA,densely dashed,line width=.58pt},
 diskname/.style={font=\small,text=amber,inner sep=.3pt},
 lab/.style={font=\footnotesize,text=ink,inner sep=1.5pt}]
 \begin{scope}
 \clip(-2.34,-1.86)rectangle(2.34,2.86);
 \fill[amber!15](-2.4,-2.4)--(0,0)--(-1,0)--(-2.4,-1.4)--cycle;
 \fill[amber!15](-1,0)--(0,1)--(0,0)--cycle;
 \fill[amber!15](-2.4,0)--(-1,0)--(-2.4,-1.4)--cycle;
 \fill[amber!15](-2.4,0)--(-1,0)--(0,1)--(-2.4,1)--cycle;
 \fill[amber!15](1,1)--(2.4,1)--(2.4,2.4)--cycle;
 \draw[cut] (-2.45,0)--(2.45,0) (-2.45,1)--(2.45,1)
 (-2.45,-2.45)--(2.45,2.45) (-2.45,-1.45)--(2.45,3.45);
 \draw[slate,line width=.85pt](0,-2)--(0,3);
 \foreach \x in {-.5,.5} \draw[lev](\x,-2)--(\x,3);
 \foreach \x/\y in {-.5/1.55,.5/.25,.5/.75,.5/1.25,.5/1.87}
    \fill[blueA](\x,\y) circle[radius=1.8pt];
 \end{scope}
 \node[diskname] at (-1.28,-.79){\(A\)};
 \node[diskname] at (-.221,.345){\(B\)};
 \node[diskname] at (-1.923,-.42){\(C\)};
 \node[diskname] at (-1.43,.495){\(D\)};
 \node[diskname] at (1.911,1.404){\(E_0\)};
 \node[lab,anchor=west] at (2.37,0){\(v=0\)};
 \node[lab,anchor=west] at (2.37,1){\(v=1\)};
 \node[lab,anchor=west] at (2.37,2.34){\(v=z\)};
 \node[lab,anchor=south] at (1.86,2.9){\(v=z+1\)};
 \node[lab,anchor=north] at (0,-1.92){\(z=0\)};
 \node[lab,anchor=south,text=blueA] at (-.5,2.9){\(-1/2\)};
 \node[lab,anchor=south,text=blueA] at (.5,2.9){\(1/2\)};
 \draw[slate,->] (-2.23,1.65)--(-2.23,2.50) node[above,lab]{\(v\)};
 \draw[slate,->] (-2.23,1.65)--(-1.84,1.65) node[right,lab]{\(z\)};
\end{tikzpicture}
\par\vspace{-2pt}
\captionof{figure}{The five disks to be carved out are shaded. Each vertical
fiber closes up through \(v=\infty\). The dots mark the windows left for
gluing, one over the negative half-axis and four over the positive one.}
\label{fig:chambers}
\endgroup
\end{center}

\begin{lemma}\label{lem:carve}
Carving the five shaded disks of Figure~\ref{fig:chambers} out of \(U\) gives a rank-four \(1\)-handlebody.
\end{lemma}
\begin{proof}
Write \(P_4\) for a four-holed sphere. Let us cut the pencil along
the real axis. We get a copy of \(P_4\times D^2\) over each half-plane.
The points where two of the deleted sections meet lie over the cut.
We keep the normal angles there, so the apparent common corners of the
shaded regions belong to disjoint disks. The local model is given in Section~A.3 of the supplement.

Slit the common boundary of the two halves along all the real
regions in Figure~\ref{fig:chambers}. Over either half-axis this gives
two \(3\)-balls, one on each side of the real \(v\)-circle. To recover
the complement of the five disks we glue back along the unshaded
regions only.

Look at the four dots over \(z>0\) in Figure~\ref{fig:chambers}.
All four regions meet the fiber at \(z=1/2\). Cut along this fiber. On either side, each ball has a disk
in its boundary, half of the fiber, with four rectangular strips
attached to it. Their union is again a disk. We can thus identify
the ball with \(D^2\times I\), with this half-fiber at one end and
the strips running along the sides. Gluing the two balls along the
strips gives \(P_4\times I\). It follows that the two halves of the
pencil are joined along a thickened fiber and give back \(P_4\times D^2\).

On the left, over \(z<0\), only the region through \(v=\infty\) remains.
Joining the two balls along this disk gives a ball. Identifying its two
copies adds the fourth \(1\)-handle.
\end{proof}

We now have \(L_-\), the five boundary circles with their disk framings.
Recall that multiplication by \(i\) identifies
the tangent and normal bundles of each real disk. An inward pointing
field along the boundary winds once in a trivialization over the disk.
Its image under multiplication by \(i\) therefore requires one
compensating turn, clockwise in the coordinates of Section~A.3.

On the six paired faces cut the pants along the real seams and the
normal circles into semicircles. The \(24\) prisms pair up to give twelve
\(1\)-handles. The five internal facets and six internal edge incidences
per prism are identified in fours and eights, giving \(30\) \(2\)-handles and
\(18\) \(3\)-handles.

The two closed circuits of faces give disk bundles over a
torus and a Klein bottle (Section~A.2), each contributing handles of
indices \(2,3,3,4\). Restoring \(S^1_t\times\nu a\) adds a \(2\)-handle
and a \(3\)-handle. Including the filling, we thus have \(34\) \(2\)-handles,
\(25\) \(3\)-handles and three \(4\)-handles.

The nine \(2\)-handles in \(E\) cancel nine \(1\)-handles. At the other end
sixteen \(2\)-handles cancel \(3\)-handles, leaving the nine components
of \(L_+(s)\).

To see this, turn the upper handles upside down. In the order on
page~4 of the verification tables, each attaching circle meets its
assigned belt sphere geometrically once and misses all subsequent ones. Slide
the other circles off that sphere and cancel. All slides stay in the
caps, preserving the marking of \(m\) and \(b\). The ranks of the lower
and upper caps are thus \(4+12-9=7\) and \((25-16)-3+1=7\), respectively.
\clearpage
\subsection{From genus 21 to genus 9}\label{sec:finish}
We will first go up to genus \(275\), keeping track of \(P\) throughout.

\begin{proof}[Proof of Theorem~\ref{main}]
Before surgery on \(E\), thicken a graph containing the \(22\) circles
of \(L_-\), \(E\) and \(L_+^0\), together with \(m\vee b\). Choose the graph
so its exterior is a handlebody. Deleting an edge away from these curves
attaches a \(3\)-dimensional \(2\)-handle to the exterior along the edge meridian.

Which edges can we delete? If a generator occurs just once in the
meridian word in some free basis, solving for it drops the free rank by
one. The meridian is then nonseparating, so the boundary stays connected
and its genus drops by one as well. The exterior is again a handlebody
(Lemma~3 of the supplement).

The graph in Section~A.4 has \(487\) edges and \(213\) vertices, giving genus \(275\).
We delete \(245\) edges, changing basis for the last two.
This leaves us in genus \(30\), with a solid torus for each of the
\(22\) circles, a thickening of a punctured torus about \(m\vee b\)
and six more \(1\)-handles.

Now do surgery on \(E\). Each framed parallel becomes a meridian.
Transferring its disk neighborhood to the exterior lowers the genus by
one, again by primitivity. This gives the genus-\(21\) splitting of \(M_E\)
with the summands listed in Section~\ref{sec:sectors}.

The disk systems on the lower and upper sides are now read off from
the framed parallels. For the outside handlebody we cut the surface
into a polygon, label its edges by words in the free group of the
handlebody and pair off inverse letters in the boundary word.
Upon gluing back, the resulting arcs give \(21\) disjoint curves, each
null-homotopic in the handlebody. Their homology classes are independent,
so they give a complete disk system (Section~A.5 of the supplement).

Write \(A,B\) for the first two handlebodies, and \(C,D\) for the
third handlebodies of \(X_1,Q\), respectively. Denote a destabilization
along a common meridian of \(A,B\) by \(AB\), and similarly for the
other pairs. Reading from left to right, the destabilizations for
\(X_1\) and \(Q\) are given by the respective words
\[
             (AC)^4(AB\,BC)^4\quad\text{and}\quad
             (AD)^4(AB\,BD)^4.
\]
Appendix~B of the supplement describes how to check the disk changes.
At genera \(12\) and \(10\) we use different meridians of \(B\) in
the two diagrams. One bounds a disk in \(C\), the other in \(D\).
They nevertheless have a common dual in \(A\). In both diagrams we
cut \(A\) along the disk bounded by this dual and attach a
\(3\)-dimensional \(2\)-handle to \(B\) along its boundary. Thus we can
continue to identify the first two handlebodies after destabilizing.

Four destabilizations of each type bring both trisections down to
\((9;3,3,3)\). The signed crossings in cyclic
order on each curve agree with those of Figures~\ref{fig:X} and
\ref{fig:Q}, respectively. Since the complementary regions are
disks, this identifies the diagrams up to diffeomorphism.
\end{proof}
\enlargethispage{1.25\baselineskip}

\end{document}